\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={An eight-vertex obstruction to spherical generation of critical cohomological Hall algebras},
  pdfauthor={Yexu Xing},pdflang={en}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\HH}{\mathcal H}
\newcommand{\SSS}{\mathcal S}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Crit}{Crit}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Hom}{Hom}
\date{}
\author{Yexu Xing}
\title{An eight-vertex obstruction to spherical generation\\of critical cohomological Hall algebras}
\begin{document}
\maketitle
\begin{abstract}
We give a quiver with eight vertices for which no infinitely mutable polynomial
potential yields a critical cohomological Hall algebra generated by vertex classes.
We use all complex representations and ordinary rational cohomology of vanishing
cycles over zero. For each such potential, a dimension vector supported on five vertices
has a degree-one space of dimension at least ten. Vertex products
span a subspace of dimension nine. Mutations of length at most four force a line to
meet a determinant quadric transversely in two points. The points give Morse
classes that extend by a proper incidence correspondence. This disproves the
existence conjecture of Gaiotto, Grygoryev and Li in the polynomial,
all-representations setting.
\end{abstract}

\section{Introduction and main result}\label{sec:main}
Gaiotto, Grygoryev and Li conjecture that every quiver admits an infinitely
mutable potential for which vertex classes generate the critical cohomological
Hall algebra (CoHA). The conjecture also predicts an isomorphism
with the spherical subalgebra for zero potential
\cite[\S\S2.1, 2.2, 2.6]{GGL}. Davison showed that spherical generation
fails for a family of infinitely mutable potentials on the Markov quiver
\cite[Propositions~2.2, 3.2 and \S3.3]{DM}. The revised conjecture
in \cite[\S2.1]{GGL} requires only one suitable potential on each quiver.

We exhibit a fixed quiver for which every infinitely mutable polynomial
potential fails this test. We work on all complex representations, with
vanishing cycles over zero. Our quiver has one double branch and five single
branches. The mutation conditions select two single branches,
possibly depending on the potential. On the resulting five vertices we
construct an open set with a smooth quotient. The cubic part determines
two isolated critical points on this quotient. Their classes extend to
the full representation space and remain independent on the open set,
whereas the vertex products restrict to a space of dimension at most one
in the same degree.

\subsection{Conventions}
Let $Q$ be a finite quiver with vertex set $Q_0$ and arrow set $Q_1$,
without loops or oriented two-cycles.
A polynomial potential $W$ is a finite complex linear combination of
positive-length oriented cycles modulo cyclic rotation. Mutation at a
vertex introduces arrows for two-step paths through it, reverses its
incident arrows, modifies the potential and splits off quadratic pairs
as recalled in Section~\ref{sec:mutation}. We call a sequence
\emph{admissible} if every reduced quiver along it has no oriented
two-cycles. A potential is \emph{infinitely mutable} if every finite
sequence without consecutive repetitions is admissible. This is
nondegeneracy in \cite[Definition~7.2]{DWZ}. Consecutive mutations at
the same vertex cancel up to right-equivalence
\cite[Theorem~5.7]{DWZ}.

Write $\N=\{0,1,\ldots\}$. For $d\in\N^{Q_0}$ put
\[
 X_d=\prod_{(\alpha:s\to t)\in Q_1}\Hom(\C^{d_s},\C^{d_t}),
 \qquad G_d=\prod_{s\in Q_0}\GL_{d_s}(\C),\qquad
 f_d=\Tr W:X_d\longrightarrow\C .
\]
Here $\GL_0(\C)$ is trivial and $g\in G_d$ sends an arrow matrix
$A_\alpha$ to $g_tA_\alpha g_s^{-1}$. We compose matrices along a path
and take the trace on each cycle. All dimensions of varieties are complex.

For a regular function $f:Y\to\C$ write $i_f:f^{-1}(0)\hookrightarrow Y$
for the inclusion and $\psi_f$ for unshifted nearby cycles. For a bounded
constructible complex $K$ of rational sheaves, write $\mathrm H^a(K)$
for its cohomology sheaves, with $\mathrm H^a(K[b])=\mathrm H^{a+b}(K)$.
We use shifted vanishing cycles $\Phi_f=\phi_f[-1]$, with triangle
\begin{equation}\label{eq:phi}
 \Phi_f K\longrightarrow i_f^*K\longrightarrow\psi_f K
 \longrightarrow(\Phi_f K)[1]
\end{equation}
as in \cite[(87) and Remark~4.5]{MS}. We extend by zero to $Y$ when
taking cohomology. In particular $\Phi_0 K=K$.

Let $\Q_Y$ be the constant sheaf, abbreviated to $\Q$ when the space
is clear. Write $\mathbb H_G$ for ordinary Borel equivariant
hypercohomology. We use the grading of \cite[\S1.1, published version]{DM},
with the dimension shift of the quotient stack $[X_d/G_d]$,
\begin{equation}\label{eq:coha}
 \HH^j_{W,d}=\mathbb H^{j+\dim X_d-\dim G_d}_{G_d}
 (X_d,\Phi_{f_d}\Q),\qquad j\in\mathbb Z .
\end{equation}
Equivalently the shift is $-\chi_Q(d,d)$, where
$\chi_Q(d,d)=\sum_{s\in Q_0}d_s^2-\sum_{(\alpha:s\to t)\in Q_1}d_s d_t$.
Put $\HH_{W,d}=\bigoplus_j\HH^j_{W,d}$ and
$\HH_W=\bigoplus_d\HH_{W,d}$.

The Hall product uses short exact sequences of representations
$0\to A\to B\to C\to0$. It pulls back from $(A,C)$ and pushes forward
to $B$, using additivity of the trace on block triangular matrices.
We use the contribution of the pair of critical values $(0,0)$ to
vanishing cycles of the sum over zero. Section~\ref{sec:flags} gives
the maps and degrees explicitly for all products needed here.
For $s\in Q_0$ let $e_s$ be the coordinate vector at $s$. The spherical
subalgebra $\SSS_W\subseteq\HH_W$ is generated by the spaces
$\HH_{W,e_s}$ and the unit. Write $\SSS^j_{W,d}=\SSS_W\cap\HH^j_{W,d}$.
A dimension vector is \emph{thin} if every entry is zero or one.

\subsection{The quiver and the obstruction}
We take $Q$ with vertices $u,v,w_0,w_1,\ldots,w_5$ and the following arrows.
The labels give their multiplicities.
\begin{equation}\label{eq:quiver}
 u\xrightarrow{\ 4\ }v,\qquad
 v\xrightarrow{\ 2\ }w_0\xrightarrow{\ 2\ }u,\qquad
 v\xrightarrow{\ 1\ }w_i\xrightarrow{\ 1\ }u\quad(1\le i\le5).
\end{equation}
For $1\le i<j\le5$ put $d_{ij}=e_u+e_v+e_{w_0}+e_{w_i}+e_{w_j}$.

\begin{theorem}\label{thm:main}
Let $W$ be a polynomial potential on \eqref{eq:quiver}. Suppose the following
mutation sequences, read from left to right, are admissible.
\begin{itemize}
\item $(w_0)$,
\item $(w_i,w_j,w_k,w_\ell)$ for all distinct $i,j,k,\ell\in\{1,\ldots,5\}$,
\item $(w_i,w_j,w_k,u)$ for all distinct $i,j,k\in\{1,\ldots,5\}$.
\end{itemize}
Then for some $1\le i<j\le5$ one has
\[
 \dim_{\Q}\SSS^1_{W,d_{ij}}=9
 \quad\text{and}\quad
 \dim_{\Q}\HH^1_{W,d_{ij}}\ge10 .
\]
\end{theorem}

\begin{corollary}\label{cor:ggl}
For the quiver \eqref{eq:quiver} there is no infinitely mutable polynomial
potential for which the critical CoHA on all representations is spherically generated.
\end{corollary}
\begin{proof}
Infinite mutability implies every hypothesis of Theorem~\ref{thm:main}.
The dimension gap precludes generation in the indicated component.
\end{proof}

Example~\ref{ex:finite} gives an explicit cubic satisfying all the
finite tests, even after adding arbitrary higher terms. More generally,
\cite[Proposition~7.3]{DWZ} provides a nonempty open condition on finitely
many coefficients for each sequence. The countable intersection in
\cite[Corollary~7.4]{DWZ} concerns completed potentials. Our result
does not require an infinitely mutable polynomial to exist, and we do
not evaluate arbitrary formal series on all representations.

Section~\ref{sec:mutation} selects the pair of branches.
Section~\ref{sec:morse} constructs the two classes.
Section~\ref{sec:flags} proves Theorem~\ref{thm:main} by computing the
space of vertex products and its restriction to the open set. To prove
independence of the products we evaluate their classes at the origin.
This avoids a quasihomogeneity hypothesis of the kind used in
\cite[Proposition~3.5]{DM}.

\section{Four mutations and a determinant}\label{sec:mutation}

\subsection{The cubic part under mutation}

Write $E=\C^4$ for the space of scalar values of the arrows from $u$ to $v$.
Use $a\in E$ for these values. Along the branch through $w_0$, use a column
$b\in\C^2$ for the arrows out of $v$ and a row $c\in(\C^2)^*$ for the arrows into $u$.
For the single branches write $b_i,c_i\in\C$ in that order.
The cubic part of $W$, evaluated in dimension one at every vertex, has the unique expression
\begin{equation}\label{eq:cubic}
 c M(a)b+\sum_{i=1}^5 c_i\ell_i(a)b_i,\qquad
 M:E\longrightarrow\Mat_2(\C),\quad \ell_i\in E^*,
\end{equation}
with $M$ linear. Each scalar monomial specifies a unique triangle up to cyclic rotation.
Hence these coefficients also give the cubic in the path algebra.

For mutation we work in the completed path algebra
$\prod_{m\ge0}\C Q_m$, where $\C Q_m$ has as basis the paths of length $m$.
Changes of arrow coordinates preserve the endpoints. We use the mutation
rule of Derksen, Weyman and Zelevinsky
\cite[Theorem~4.6, Proposition~4.15, (5.8)--(5.9) and Definition~5.5]{DWZ}.
At a vertex $k$, each path $i\xrightarrow{\alpha}k\xrightarrow{\beta}j$
gives a composite arrow $[\beta\alpha]:i\to j$.
Reverse the incident arrows, replace these paths in cyclic words by their composites,
and add the triangles $[\beta\alpha]\alpha^*\beta^*$, where the stars denote reversed arrows.
Paths are written in composition order. One then splits off the quadratic pairs.

Suppose a premutation gives $p$ arrows in one direction between two
vertices and $q$ in the other. A quadratic pairing of rank $r$ removes
$r$ arrows in each direction. Thus admissibility requires $r=\min(p,q)$.
In suitable linear coordinates the entire quadratic part is a sum of
pairs $x_s y_s$. The subsequent splitting uses substitutions tangent
to the identity. If the quadratic corrections to $x_s,y_s$ are $X_s,Y_s$,
respectively, the change in the cubic part is, up to cyclic rotation,
\[
 \sum_s (X_s y_s+x_s Y_s).
\]
Every summand contains a paired variable. Consequently the reduced cubic
is obtained by setting the paired variables to zero in the original
premutated cubic after the linear change. This calculation requires no
evaluation of a formal change of coordinates on representations.

For $I\subseteq\{1,\ldots,5\}$ put
$E_I=\bigcap_{i\in I}\ker\ell_i$, with $E_\varnothing=E$.

\begin{lemma}\label{lem:ranks}
Suppose the sequences in Theorem~\ref{thm:main} are admissible.
Then $M$ is invertible as a linear map and any four of the $\ell_i$ are independent.
If $|I|=3$, every nonzero $a\in E_I$ satisfies $\det M(a)\ne0$.
\end{lemma}

\begin{proof}
Mutation at $w_0$ pairs four composite arrows with the four arrows from $u$ to $v$.
Its quadratic matrix is the coefficient matrix of $M$ up to reordering and transpose.
This proves invertibility.

Next mutate distinct single branches in order. After mutating the branches indexed
by a set $J$ of size at most four, the remaining direct arrows from $u$ to $v$ have
scalar value space $E_J$. The cubic coefficients on the untouched
branches are the restrictions of \eqref{eq:cubic} to $E_J$.

We prove both assertions by induction, starting with $J=\varnothing$.
For $|J|<4$, mutating at a new $w_i$ introduces one composite
$\delta_i:v\to u$. Its quadratic pairing is $\delta_i\ell_i(a)$ for
$a\in E_J$. Indeed, between successive visits to $u$ a cycle runs to
$v$ along a direct arrow or a reversed branch and returns along an
untouched branch. A cycle making two or more returns has length at least
four even after all passages through $w_i$ are contracted. With just one
return, the new quadratic term comes precisely from a direct arrow
followed by the branch through $w_i$. Any new cubic from a longer word
contains $\delta_i$, as does the added triangle.

There is still a direct arrow, so admissibility forces
$\ell_i|_{E_J}\ne0$. Choose $a_0\in E_J$ with $\ell_i(a_0)=1$ and write
$a=a'+t a_0$ with $a'\in E_{J\cup\{i\}}$. The paired coordinates are
$\delta_i,t$. Setting them to zero leaves precisely the claimed
restrictions on the other branches. This proves the induction and the
independence of any four forms.

After three such mutations exactly one direct arrow remains. Now mutate at $u$.
Name the surviving arrow $x:u\to v$ and choose a generator $a$ of the
line $E_I$ so that its scalar value $\lambda$ corresponds to $\lambda a$.
Use the labels $b^{(s)},c^{(r)}$ for the individual
arrows of the double branch. The two composites $[x c^{(r)}]$ oppose
the two arrows $b^{(s)}$. Their quadratic pairing is
\[
 \sum_{r,s=1}^2 M(a)_{rs}\,[x c^{(r)}]\,b^{(s)} .
\]
No other paths through $u$ have these endpoints. A cycle visiting $u$
twice or more has at least three edges per visit before contraction
and at least two afterwards. With one visit only a triangle can
produce a quadratic term. Full cancellation therefore forces
$\det M(a)\ne0$.
\end{proof}

\subsection{Five normals in four dimensions}

\begin{lemma}\label{lem:pair}
Write $\PP(V)$ for the space of lines in a complex vector space $V$.
Under the hypotheses of Lemma~\ref{lem:ranks}, there are distinct indices $i,j$
such that the restriction of $a\mapsto\det M(a)$ to
$E_{\{i,j\}}$ has two distinct zeros on the projective line $\PP(E_{\{i,j\}})$.
\end{lemma}

\begin{proof}
Set $q(a)=\det M(a)$ and
$B(a,a')=(q(a+a')-q(a)-q(a'))/2$.
The form $B$ is nonsingular since $M$ is an isomorphism and the determinant
on two-by-two matrices is a nonsingular quadratic form. Let $n_i\in E$ be
defined by $B(n_i,-)=\ell_i$. Put $G=(B(n_i,n_j))_{1\le i,j\le5}$.
For $|I|\le4$ the normals with indices in $I$ form a basis of their
span $V_I$. We have $E_I=V_I^\perp$ and
\[
 \operatorname{rad}(B|_{V_I})=V_I\cap E_I
 =\operatorname{rad}(B|_{E_I}).
\]
Thus the principal submatrix $G_I$ is invertible precisely when the
restriction of $B$ to $E_I$ is nonsingular. For $|I|=3$ the latter
space is a line, and Lemma~\ref{lem:ranks} gives $B(a,a)\ne0$ for a
generator $a$. All principal minors of order three are therefore nonzero.

Suppose every principal minor of order two vanishes. Then
$G_{ij}^2=G_{ii}G_{jj}$. A zero diagonal entry would give a zero row,
impossible since the normals span $E$ and none is zero. Scale the normals
to give diagonal entries one. All off-diagonal entries now belong to
$\{1,-1\}$. A principal triple with off-diagonal entries $r,s,t$ has
determinant $2(rst-1)$, so $rst=-1$. Change signs to make the off-diagonal
entries of the first row all $-1$. The triple condition makes every other
off-diagonal entry $-1$ as well. The resulting matrix is $2I_5-J_5$, where $I_5$ is the identity and
$J_5$ has every entry one. Its eigenvalues are $2$ with multiplicity four
and $-3$ with multiplicity one. This contradicts $\rank G\le4$.
Hence some $G_{\{i,j\}}$ is invertible. On the corresponding plane
$E_{\{i,j\}}$ the binary form $q$ has nonzero discriminant, so it has two
distinct projective zeros over $\C$.
\end{proof}

\begin{example}\label{ex:finite}
Write $a=(a_1,a_2,a_3,a_4)$ and let $\mathrm i^2=-1$. Consider the cubic data
\[
 M(a)=\begin{pmatrix}
 a_1+\mathrm i a_2&a_3+\mathrm i a_4\\
 -a_3+\mathrm i a_4&a_1-\mathrm i a_2
 \end{pmatrix},
 \qquad \ell_k(a)=\sum_{s=1}^4 k^{s-1}a_s\quad(1\le k\le5).
\]
Here $\det M(a)=\sum_{s=1}^4a_s^2$, so $M$ is an isomorphism.
Any four forms are independent by the Vandermonde determinant. Each
$E_I$ for $|I|=2$ or $3$ is the complexification of a real subspace on
which the real dot product is positive definite. In particular all ten
pairs work in Lemma~\ref{lem:pair}.

Any polynomial potential with this cubic part passes the finite tests
of Theorem~\ref{thm:main}. Indeed, the pairings in the proof of
Lemma~\ref{lem:ranks} have full rank at $w_0$ and at every successive
single branch. After three single mutations indexed by $I$, the arrows
into $u$ come from the untouched branches, and those out of $u$ go to
$v$ or to a mutated branch. At the last mutation at $u$, composites
ending at a mutated branch have no opposing arrows. For the composites
ending at $v$, the pairings are $M(a)$ and $\ell_s(a)$ for the remaining
single branches $s\notin I$, with $a$ a generator of $E_I$. The matrix
is invertible by the preceding real form argument, and each scalar is
nonzero by independence of four forms. Thus all two-cycles cancel.
This verifies the stated tests without asserting infinite mutability.
\end{example}

\section{Two classes on a five-vertex support}\label{sec:morse}

Fix $i<j$ as in Lemma~\ref{lem:pair}. Put $d=d_{ij}$ and
$S=\{u,v,w_0,w_i,w_j\}$. This thin dimension vector has support $S$.
The space $X=X_d$ is $\C^{12}$ with coordinates
$a,b,c,b_i,c_i,b_j,c_j$ as in \eqref{eq:cubic}.
Write $T=G_d=(\C^*)^S$ and $f=f_d$. For $g\in T$ an arrow from $r$ to
$s$ is multiplied by $g_s/g_r$.
On the invariant open set
\[
 U=\{a\ne0,\ b\ne0,\ b_i b_j\ne0\}
\]
every vertex of $S$ can be reached from $u$ along nonzero arrows.

\subsection{The quotient and its critical points}

Write $P=\PP(E)\times\PP(\C^2)$, where projective spaces parametrize lines.
For $(L,D)\in P$ consider the vector space
\begin{equation}\label{eq:bundle}
 (L\otimes D\otimes(\C^2)^*)\oplus L\oplus L .
\end{equation}
Let $B_0$ be the total space of this rank-four bundle over $P$.
Its dimension is $4+4=8$.
The quotient map $\rho:U\to B_0$ sends a point to
\[
 \big(\C a,\C b\,;\ a\otimes b\otimes c,\ a b_i c_i,\ a b_j c_j\big).
\]
The common scalar torus $\Delta=\{g\in T:g_s=g_u\text{ for all }s\in S\}$
acts trivially. The subgroup $T'=\{g\in T:g_u=1\}$ acts freely on $U$.
Indeed, choose nonzero entries $\alpha$ of $a$ and $\beta$ of $b$.
The unique element of $T'$ normalizing these entries and $b_i,b_j$
to one has
\[
 g_v=\alpha^{-1},\qquad g_{w_0}=(\alpha\beta)^{-1},\qquad
 g_{w_s}=(\alpha b_s)^{-1}\quad(s=i,j).
\]
The return coordinates become $\alpha\beta c$ and $\alpha b_s c_s$.
These are precisely the fibre coordinates in \eqref{eq:bundle} in the
frames $a/\alpha,b/\beta$. Hence $\rho$ identifies $U/T'$ with $B_0$,
and each orbit has stabilizer $\Delta$ in $T$.

Let $h$ be the function on $B_0$ induced by $f|_U$. On a normalized
slice use $a,b,c,c_i,c_j$ for the normalized coordinates, $z$ for the
four base coordinates and $\xi=(c,c_i,c_j)$ for the fibre row. Then
\begin{equation}\label{eq:section}
 h(z,\xi)=\xi\,s(z)+R(z,\xi),\qquad
 s(z)=\begin{pmatrix} M(a)b\\ \ell_i(a)\\ \ell_j(a)\end{pmatrix},
 \qquad R\in(\xi_1,\ldots,\xi_4)^2 .
\end{equation}
Indeed, every cycle longer than a triangle returns to $u$ at least
twice and thus contributes at least two fibre factors.

\begin{lemma}\label{lem:two}
On the zero section of $B_0$ the function $h$ has exactly two critical points.
Both have value zero and nonsingular Hessian. Each gives a direct summand
$\Q$ in $\mathbb H^8(B_0,\Phi_h\Q)$.
\end{lemma}

\begin{proof}
Along the zero section the base derivatives vanish, and the fibre
derivatives are exactly the four coefficients in \eqref{eq:section}.
The two scalar equations $\ell_i(a)=\ell_j(a)=0$ cut out a projective
line in $\PP(E)$ transversely. On this line the equation $M(a)b=0$
has a solution precisely at the two simple roots in Lemma~\ref{lem:pair}.
At each root $M(a)$ is nonzero since $M$ is injective and $a\ne0$,
so it has rank one. The kernel determines a unique line $\C b$.

The four coefficients in \eqref{eq:section} have independent differentials
at both solutions. In fact, after imposing the two scalar equations, pivot on
a nonzero matrix entry. One row then solves for the affine coordinate of
$\C b$, and substitution in the other row gives the determinant divided by
the pivot, up to sign. The remaining derivative is nonzero by simplicity.
Thus $J=Ds$ is invertible at both zeros. By \eqref{eq:section} the
Hessian at either point, in the order $(z,\xi)$, is
\[
 \begin{pmatrix}0&J^{\mathsf t}\\ J&H_{\xi\xi}\end{pmatrix}.
\]
The higher terms affect only $H_{\xi\xi}$. The first block row forces
the fibre part of any kernel vector to vanish, and the second forces its
base part to vanish.

At either point $p$ the holomorphic Morse lemma gives a sum of eight
squares. In this case the normal form follows directly by writing the
germ in centred coordinates $w$ as $w^{\mathsf t}A(w)w$ with $A$ symmetric
and holomorphic. After a linear change $A(0)=I_8$, so the convergent
binomial series gives a symmetric square root of $A$ near zero.
The map $w\mapsto A(w)^{1/2}w$ has derivative $I_8$ at zero.

For a small positive value $\epsilon$, the local Milnor fibre $F_p$
retracts onto a real seven-sphere. In coordinates $x+\mathrm i y$
we have $x\perp y$ and $\|x\|^2=\epsilon+\|y\|^2$. Shrinking $y$ to
zero and rescaling $x$ accordingly stays in the Milnor ball.
By \eqref{eq:phi} and \cite[Example~4.15 and Proposition~4.16]{MS},
\[
 \mathrm H^m(\Phi_h\Q)_p\simeq\widetilde H^{m-1}(F_p,\Q),\qquad
 \operatorname{supp}\Phi_h\Q\subseteq\Crit(h)\cap h^{-1}(0).
\]
The stalk is therefore $\Q$ in degree eight and zero otherwise.
Each point is open and closed in this critical locus because it is
isolated and closed. The two point contributions split off in
hypercohomology even if there are other critical points away from the
zero section.
\end{proof}

\subsection{Extension by a proper incidence map}

Local Morse classes on an open set need not extend to the ambient space.
Here the directions of the two nonzero vectors give a proper map that
allows both classes to extend.

\begin{lemma}\label{lem:lift}
The image of the restriction
\[
 \mathbb H_T^8(X,\Phi_f\Q)\longrightarrow
 \mathbb H_T^8(U,\Phi_{f|_U}\Q)
\]
has dimension at least two.
\end{lemma}

\begin{proof}
Define
\[
 \Gamma=\{(x,L,D)\in X\times P:a(x)\in L,\ b(x)\in D\}.
\]
Over $(L,D)$ the free coordinates are $a\in L$, $b\in D$ and the six
entries of $c,b_i,c_i,b_j,c_j$. Thus $\Gamma$ is a rank-eight vector
bundle over $P$, smooth of dimension twelve. It is closed in $X\times P$,
so projectivity of $P$ makes the projection $p:\Gamma\to X$ proper.
Over $U$ the lines are determined by $a,b$, so $p$ is an isomorphism.
There is a morphism $q:\Gamma\to B_0$ given by
\[
 (x,L,D)\longmapsto (L,D\,;\ a\otimes b\otimes c,\ a b_i c_i,\ a b_j c_j).
\]
The formula makes sense even when $a$ or $b$ is zero. The torus acts
trivially on $P$ and $B_0$, $p$ is equivariant and $q$ is invariant.
On $p^{-1}(U)$ we have $q=\rho\circ p$. Thus
$f\circ p=h\circ q$ on a dense open subset, hence on all of $\Gamma$.

We give the cohomological maps explicitly. For a morphism $r:Y\to Z$
and a function $g$ on $Z$, there is a natural map
\begin{equation}\label{eq:pull}
 \Phi_g\Q_Z\longrightarrow Rr_*\Phi_{g\circ r}\Q_Y .
\end{equation}
This is the map of \cite[\S2.2, (19)--(20)]{DC}, obtained by pullback
on cohomology with supports in $\{\operatorname{Re}g\le0\}$ and restriction
to the zero fibre. When $r$ is smooth, the adjoint of
\eqref{eq:pull} is the isomorphism
$r^*\Phi_g\Q_Z\simeq\Phi_{g\circ r}\Q_Y$
\cite[(23)]{DC}.

For a proper $r$ between smooth spaces, set $k=\dim Z-\dim Y$.
Complex orientations identify the Verdier dual of the unit
$\Q_Z\to Rr_*\Q_Y$, shifted by $-2\dim Y$, with the trace
$Rr_*\Q_Y\to\Q_Z[2k]$. It gives the map
\begin{equation}\label{eq:trace}
 Rr_*\Phi_{g\circ r}\Q_Y\simeq\Phi_g Rr_*\Q_Y
 \longrightarrow(\Phi_g\Q_Z)[2k].
\end{equation}
Here and below we use proper and smooth base change for vanishing cycles
\cite[Proposition~4.19(1)--(2)]{MS}. For $k=0$ the trace restricts
to the identity wherever $r$ is an isomorphism.

We apply these maps on finite Borel models. For $N\ge 1$ put
$F_N=(\C^N\setminus\{0\})^5$ with componentwise scalar action and
$Y_N=(Y\times F_N)/T$ for a $T$-space $Y$. The base of this bundle is
$B_N=F_N/T=(\PP^{N-1})^5$.
Write $p_N:\Gamma_N\to X_N$ for the induced map,
$q_N:\Gamma_N\to B_0$ for the map induced by $q$, and $f_N$ for the
function induced by $f$. In local trivializations over $B_N$,
$p_N$ is a product with $p$, so it is proper with smooth source and target
of equal dimension. Applying \eqref{eq:pull} to $q_N$, which need not be smooth, and \eqref{eq:trace}
to $p_N$ gives
\[
 \mathbb H^8(B_0,\Phi_h\Q)
 \longrightarrow\mathbb H^8(\Gamma_N,\Phi_{f_N\circ p_N}\Q)
 \longrightarrow\mathbb H^8(X_N,\Phi_{f_N}\Q).
\]
On $U_N$ the composite restricts to smooth pullback along
$\rho_N:U_N\to B_0$. In the slice charts this map is a projection with
nonempty fibre $(T/\Delta\times F_N)/T\simeq F_N/\Delta$. Each point class pulls back to the constant
degree-zero class on its fibre, with its original shift by eight.
The two pullbacks are independent since the two fibres are disjoint
and each splits off on the support.

Finally these restriction maps stabilize in degree eight
\cite[\S2.4, (31) and the subsequent inverse limit]{DC}.
For $Y=X$ or $U$ let $g=f|_Y$ and $g_N$ be the induced function.
In local product charts over $B_N$ the complex $\Phi_{g_N}\Q$ is
pulled back from $Y$. In particular the inclusions obtained by appending
a zero coordinate in each factor of $F_N$ identify the restricted
complexes. Since $B_N$ is simply connected, the Leray spectral sequence has
\[
 E_2^{a,b}=H^a(B_N,\Q)\otimes\mathbb H^b(Y,\Phi_g\Q)
 \ \Longrightarrow\ \mathbb H^{a+b}(Y_N,\Phi_{g_N}\Q).
\]
It lies in the first quadrant by \eqref{eq:phi}, since unshifted
nearby cycles of $\Q$ have no negative cohomology. The restriction
$H^a(B_{N+1},\Q)\to H^a(B_N,\Q)$ is an isomorphism for $a\le2N-1$.
For $N\ge5$ comparison thus gives an isomorphism in total degree eight
on the abutments, compatibly with restriction from $X$ to $U$.
The rank bound on the finite models passes to equivariant cohomology.
\end{proof}

\section{Flag classes and the dimension gap}\label{sec:flags}

We finish by comparing the two classes of Lemma~\ref{lem:lift} with
the products of vertex classes. Throughout this section the dimension vector
is the one fixed in Section~\ref{sec:morse}. Thus $\dim X-\dim T=7$, so
cohomological degree one in \eqref{eq:coha} means unshifted degree eight.

\subsection{Orders of the vertices}

For $s\in S$ let $t_s$ be the first Chern class of the character
$g\mapsto g_s$ of $T$. The vertex space before the shift in
\eqref{eq:coha} is $H^*(B\C^*,\Q)=\Q[t_s]$ with $|t_s|=2$, since
$X_{e_s}$ is a point and $f_{e_s}=0$. Thus $t_s^{m_s}$ has shifted
degree $2m_s+1$ for $m_s\in\N$. We call $1=t_s^0$ the lowest
vertex class at $s$.

Every word in dimension $d$ uses the five vertices exactly once.
In any decomposition of a thin dimension vector the two summands have
disjoint supports. Every cycle of our quiver contains both $u$ and $v$,
so at least one of the two trace functions is identically zero.
Consequently the zero fibre of the sum is exactly the product of the
two zero fibres. The exterior product in \cite[\S2.5, (32)]{DC}
therefore suffices, with no assumption on other critical values
as in \cite[Remark~2.10]{DC}.

Read a word in the order $\sigma$ in which the factors are added to
an increasing flag, beginning with the smallest nonzero subobject.
Let $Z_\sigma\subset X$ be the coordinate subspace obtained by setting
every arrow from an earlier vertex to a later one equal to zero.
Let $k_\sigma$ be the number of these arrows, counted with multiplicity.
There is only one flag of graded vector spaces of this type. It is a
flag of subrepresentations precisely on $Z_\sigma$. All nonzero arrows
on this subspace point backwards in the order, so $f|_{Z_\sigma}=0$.

\begin{lemma}\label{lem:word}
Up to a sign, the product associated to $\sigma$ with inputs
$t_s^{m_s}$ is the image of $\prod_{s\in S}t_s^{m_s}$ under
\[
 H_T^*(Z_\sigma,\Q)\longrightarrow
 \mathbb H_T^{*+2k_\sigma}(X,\Phi_f\Q)
\]
given by \eqref{eq:trace} for the inclusion $Z_\sigma\hookrightarrow X$.
In particular its unshifted degree is $2k_\sigma+2\sum_{s\in S}m_s$.
\end{lemma}

\begin{proof}
We spell out the Hall correspondence of
\cite[\S\S2.7, 3.2, (50)--(63) and Remark~3.6]{DC}
in this dimension. The description by dual compact supports there gives
ordinary cohomology on our smooth finite models by Verdier duality
\cite[Remark~2.1, (18)]{DC} and the compatibility of $\phi_f[-1]$
with duality \cite[Theorem~4.21]{MS}. In particular the proper
pushforward is \eqref{eq:trace}. For potentials admitting a cut, compare
\cite[\S4.1, Lemma~4.1]{Xing}.

For $A\subseteq S$ abbreviate $X_{\sum_{r\in A}e_r}$ and its trace by
$X_A,f_A$. Suppose the initial part of the order uses $A$ and the next
vertex is $s\notin A$. In $X_{A\cup\{s\}}$ the extension locus $D$ is
defined by setting the arrows from $A$ to $s$ to zero. The correspondence is
\[
 X_A\times X_{e_s}\ \xleftarrow{\ \pi\ }\ D\
 \xrightarrow{\ \iota\ }\ X_{A\cup\{s\}} .
\]
The maps are equivariant for $(\C^*)^{A\cup\{s\}}$, including the new
scalar factor at $s$. The stabilizer of the graded subspace is this
whole group, so no change of group is needed. The map $\pi$ is a vector
bundle with free coordinates the arrows from $s$ to $A$, and $\iota$
is a closed embedding. The trace on $D$ is $f_A\circ\pi$ after identifying
the left-hand space with $X_A$.

The claim is clear for one vertex. At the next step the inverse image
under $\pi$ of the previous flag locus is the new flag locus inside $D$.
Smooth pullback of the preceding Gysin map along $\pi$ gives the Gysin
map of this inverse image. Indeed the square is a product with the
free arrow space in local bundle charts, and the normal bundle pulls
back. Composing with the pushforward for $\iota$ gives the Gysin map
of the composite embedding by functoriality of the trace. Each forbidden
arrow contributes one to the codimension exactly at the step when its
target is added. The vertex powers pull back from the classifying spaces
to their product on the flag locus. Since $\Phi_0\Q=\Q$ there, the
induction proves the formula, including the degree.
\end{proof}

Put $R=\{0,i,j\}$ and $r_0=2$, $r_i=r_j=1$. If $u$ precedes $v$,
the four direct arrows are forbidden. Avoiding any further forbidden
arrow requires $u$ to precede every $w_s$ and every $w_s$ to precede $v$.
If $v$ precedes $u$, a branch contributes $2r_s$ when $w_s$ is between
them and $r_s$ otherwise. Thus $k_\sigma\ge4$ in both cases, since
$\sum_{s\in R}r_s=4$.

By Lemma~\ref{lem:word}, unshifted degree eight requires $k_\sigma=4$
and $m_s=0$ at every vertex. For $u$ before $v$ the only subspace at
equality is $a=0$. For $v$ before $u$ we may place each $w_s$ before $v$
or after $u$, independently. The first placement kills the return block
to $u$ and the second kills the outgoing block from $v$. This gives
$2^3=8$ more subspaces. Every placement is attained by an order.
Orders defining the same subspace have the same input unit and the same
embedding, hence give the same class up to sign.

\subsection{Independence and restriction}

\begin{lemma}\label{lem:euler}
The nine degree-one classes just described are independent for every polynomial
potential on this quiver. Eight of them restrict to zero on $U$.
\end{lemma}

\begin{proof}
The first map in \eqref{eq:phi} and the inclusion of the origin give
\[
 \mathbb H_T^8(X,\Phi_f\Q)\longrightarrow
 H_T^8(f^{-1}(0),\Q)\longrightarrow H^8(BT,\Q).
\]
For each flag class this composite gives, up to sign, the equivariant
Euler class of the forbidden coordinates. Indeed, the natural map is the identity for the
zero function on the flag space. Its compatibility with proper base change
and naturality for the Gysin morphism identify the image with the ordinary
Gysin class restricted to the origin. On a finite model this is the
restriction of a vector subbundle class to the zero section, hence the
top Chern class of the quotient bundle.

Put $x=t_v-t_u$ and $y_s=t_{w_s}-t_v$ for $s\in R$.
Together with $t_u$ these four differences give linear coordinates in
$H^*(BT,\Q)=\Q[t_s\mid s\in S]$. Since the return character has first Chern class $-x-y_s$,
the nine images up to signs are
\begin{equation}\label{eq:euler}
 x^4,\qquad
 \prod_{s\in R}p_s,\qquad
 p_s\in\{y_s^{r_s},(x+y_s)^{r_s}\}.
\end{equation}
Over $\Q(x)$ each pair is linearly independent in its own variable.
Indeed evaluation at $y_s=0$ and $y_s=-x$ separates the two choices.
The eight simultaneous evaluations separate the eight products. Their span does not contain $x^4$,
because no nonzero constant in $y_0$ belongs to the span of
$y_0^2$ and $(x+y_0)^2$, even over $\Q(x,y_i,y_j)$.
This proves the required independence over $\Q$.

The subspace $a=0$ misses $U$. Of the eight other subspaces, only the one
setting all returns to zero meets $U$. The assertion follows from support
of the Gysin maps.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemmas~\ref{lem:ranks} and \ref{lem:pair} choose the five vertices.
Recall that $d=d_{ij}$ and $\dim X-\dim T=12-5=7$, so
$\HH^1_{W,d}=\mathbb H_T^8(X,\Phi_f\Q)$. Lemma~\ref{lem:word} and the
count of minimal orders give nine spanning classes for $\SSS^1_{W,d}$.
Lemma~\ref{lem:euler} proves their independence.

Let $\mathrm{res}$ denote restriction to $U$ in unshifted degree eight.
Eight of the nine independent classes belong to $\ker(\mathrm{res})$
by Lemma~\ref{lem:euler}. On the other hand, Lemma~\ref{lem:lift} gives
two classes with independent restrictions. Thus
\[
 \dim_\Q\HH^1_{W,d}
 =\dim_\Q\ker(\mathrm{res})+\dim_\Q\operatorname{im}(\mathrm{res})
 \ \ge\ 8+2=10.
\]
Since $\mathrm{res}(\SSS^1_{W,d})$ has dimension at most one, at least
one of the two lifted classes lies outside the spherical subalgebra.

Passing from the five vertices to the original quiver changes neither
space in this dimension vector. Arrows incident with a zero space give
no coordinates, and dimensions add in every Hall product. This proves
the theorem.
\end{proof}

\clearpage
\pdfbookmark[1]{Acknowledgements}{ack}
\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\begingroup
\pdfbookmark[1]{References}{refs}

\endgroup

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par
\end{document}